\documentclass[11pt,a4paper]{article}
\usepackage[margin=3cm,footskip=30pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{microtype}
\usepackage{indentfirst,enumitem,needspace,etoolbox}
\usepackage{tikz}
\usepackage{hyperref}
\usepackage{bookmark}
\usepackage[all]{hypcap}
\hypersetup{
  colorlinks=true,linkcolor=blue,citecolor=red,urlcolor=blue,
  bookmarksnumbered=true
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}
  {2.46ex plus .6ex minus .2ex}{1.2ex plus .2ex}
  {\normalfont\large\bfseries\centering}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}
  {2ex plus .5ex minus .2ex}{.8ex plus .2ex}
  {\normalfont\normalsize\bfseries}}
\makeatother
\renewenvironment{abstract}{
  \vspace{-6pt}
  \begin{center}\normalfont\bfseries\abstractname\vspace{-5pt}\end{center}
  \begin{list}{}{
    \setlength{\leftmargin}{36pt}\setlength{\rightmargin}{36pt}
    \setlength{\listparindent}{1.5em}\setlength{\itemindent}{1.5em}
    \setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
  \item\relax\normalfont
}{\end{list}\vspace{3.2pt}}
\newcommand{\keywords}[1]{\par\smallskip\noindent\textbf{Keywords.} #1\par}
\newcommand{\msc}[1]{\par\noindent\textbf{Mathematics Subject Classification.} #1\par}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{observation}[theorem]{Observation}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{claim}[theorem]{Claim}
\theoremstyle{definition}

\theoremstyle{remark}

\newenvironment{theoremproof}[1]
  {\begin{proof}[\textbf{Proof of Theorem~\ref{#1}}]}{\end{proof}}

\setlist[enumerate,1]{wide=17pt,nosep,label=(\roman*),ref=\roman*,
  font=\normalfont,labelsep=.333em}
\newcommand{\partref}[1]{\textup{(\ref{#1})}}
\newcounter{condition}
\renewcommand{\thecondition}{\roman{condition}}

\newcommand{\conditem}[1]{\refstepcounter{condition}\item[(\thecondition)]\label{#1}}

\apptocmd{\thebibliography}{
  \setlength{\itemsep}{1pt plus .5pt minus .7pt}
  \setlength{\parsep}{0pt}\setlength{\parskip}{0pt}}{}{}

\usepackage{booktabs}
\usetikzlibrary{arrows.meta}
\newcommand{\fst}{\operatorname{first}}
\newcommand{\lst}{\operatorname{last}}
\newcommand{\res}{\mathcal R}
\newcommand{\sig}{\partial}
\newcounter{algorithm}

\begin{document}
	\title{Hamiltonian connectivity and weighted paths in digraphs}
	\author{Gengtao Liu \thanks{Corresponding author: lgtgt1@163.com}	 \\	School of Mathematics and Statistics, Ningxia University, Yinchuan, China  750021\\ }  
	\date{}

\maketitle

\begin{abstract}
Bang-Jensen, Gutin and Huang conjectured that a $4$-strong extended tournament $D$ has a Hamilton $(x,y)$-path whenever $D$ has a spanning subdigraph consisting of an $(x,y)$-path and possibly some cycles, all vertex-disjoint. We disprove the conjecture by constructing extended tournaments $D$ of arbitrarily large connectivity with $\kappa(D)=\alpha(D)+1$ in which every ordered pair of distinct vertices admits such a spanning subdigraph, but some ordered pair admits no Hamilton path. For extended semicomplete digraphs of order at least three having at most one part of order one, we characterize Hamiltonian connectivity by $2$-strong connectivity and the condition $|N^+(X)|\ge |X|+1$ for every nonempty proper vertex set $X$. We give a polynomial algorithm for finding a maximum-weight $(x,y)$-path in locally semicomplete digraphs with nonnegative integer vertex weights. In particular, this solves the conjecture on longest $(x,y)$-paths in semicomplete digraphs and the locally semicomplete case of the conjecture on Hamilton $(x,y)$-paths.
\end{abstract}
\msc{05C45, 05C20, 05C85.}

\section{Introduction}\label{sec:intro}

The existence of Hamilton paths with prescribed initial and terminal vertices is a natural strengthening of the Hamilton path problem in digraphs. A digraph $D$ is \textbf{Hamiltonian-connected} if $D$ has a Hamilton $(x,y)$-path for every choice of distinct vertices $x,y\in V(D)$. For distinct vertices $x,y$ of $D$, an \textbf{$(x,y)$-factor} is a spanning subdigraph consisting of an $(x,y)$-path and possibly some cycles, all vertex-disjoint. In particular, a necessary condition for $D$ to have a Hamilton $(x,y)$-path is that $D$ has an $(x,y)$-factor.

A digraph is \textbf{semicomplete} if every two distinct vertices are adjacent and \textbf{locally semicomplete} if the in-neighbourhood and the out-neighbourhood of every vertex induce semicomplete digraphs. For a digraph $Q$ with vertex set $[d]$, let $\boldsymbol{Q[I_1,\ldots,I_d]}$ denote the digraph obtained by replacing each $i\in[d]$ by a nonempty independent set $I_i$ and each arc $ij\in A(Q)$ by all arcs from $I_i$ to $I_j$. The sets $I_1,\ldots,I_d$ are called the \textbf{parts}, and $Q$ is called the \textbf{quotient}. If $Q$ is semicomplete, then $Q[I_1,\ldots,I_d]$ is an \textbf{extended semicomplete digraph}; if $Q$ is a tournament, then $Q[I_1,\ldots,I_d]$ is an \textbf{extended tournament}.

Thomassen~\cite{Thomassen} proved that every $4$-strong tournament is Hamiltonian-connected and that the bound is best possible (see~\cite[Theorem~7.3.4]{BG} for the semicomplete case). Bang-Jensen, Gutin and Huang~\cite{BGH} characterized extended tournaments having Hamilton paths between prescribed unordered ends. For ordered ends they proposed the following conjecture.
\begin{conjecture}\label{conj:factor}
\cite{BGH} (see also~\cite[Conjecture~7.3.9]{BG} and the broader formulation in~\cite[Conjecture~2]{BJ}). Let $D$ be a $4$-strong extended tournament and let $x,y$ be distinct vertices of $D$. If $D$ has an $(x,y)$-factor, then $D$ has a Hamilton $(x,y)$-path.
\end{conjecture}
In this paper, we disprove Conjecture~\ref{conj:factor} even under the additional assumption that $D$ has a $(u,v)$-factor for every choice of distinct vertices $u,v\in V(D)$.
\begin{theorem}\label{negative}
For every integer $t\ge3$, there is an extended tournament $D_t$ of order
$3t+3$ with $\kappa(D_t)=\alpha(D_t)+1=t+1$ such that $D_t$ has a
$(u,v)$-factor for all distinct $u,v\in V(D_t)$. There are distinct
vertices $x,z,y$ such that the path in every $(x,y)$-factor is $xzy$
and $D_t-\{x,z,y\}$ has a Hamilton cycle.
\end{theorem}

Thus no fixed connectivity bound can replace $4$ in Conjecture~\ref{conj:factor}. The same examples disprove the formulation for extended semicomplete digraphs in~\cite[Conjecture~2]{BJ}. In a related construction, Granet~\cite[Section~4.1]{Granet} reversed a triangle in a regular tripartite tournament and observed that no Hamilton cycle uses any of the three reversed arcs.

Gutin~\cite{GutinHC} characterized Hamiltonian extended semicomplete digraphs by strong connectivity and the existence of a cycle factor. Bang-Jensen and Gutin~\cite[Theorem~4.2]{BG97} established the corresponding characterization for extended locally semicomplete digraphs. We characterize Hamiltonian-connected extended semicomplete digraphs when at most one part has order one. For related results on weak Hamiltonian connectivity and quasi-Hamiltonian paths in multipartite digraphs, see~\cite{BM,BMS,LGS,BWY} and the surveys~\cite{GutinSurvey,BG98,BJ}.

For $X\subseteq V(D)$, let $\boldsymbol{N_D^+(X)}=\bigcup_{v\in X}N_D^+(v)$ and $\boldsymbol{N_D^-(X)}=\bigcup_{v\in X}N_D^-(v)$. Thus $N_D^+(X)$ and $N_D^-(X)$ may meet $X$. We omit the subscript $D$ when there is no ambiguity.
\begin{theorem}\label{positive}
An extended semicomplete digraph $D$ of order at least three in which
at most one part has order one is Hamiltonian-connected if and only if
$D$ is $2$-strong and
\begin{equation}\label{expansion}
 |N^+(X)|\ge |X|+1\qquad\text{for every }\varnothing\ne X\subsetneq V(D).
\end{equation}
One can test these conditions and, when they hold, find a Hamilton path
with any prescribed distinct ends in polynomial time. The conditions
need not suffice when two parts have order one.
\end{theorem}

We next consider algorithms for paths with prescribed ends. Bang-Jensen, Manoussakis and Thomassen~\cite{BMT} gave a polynomial algorithm for the Hamilton $(x,y)$-path problem in semicomplete digraphs. Bang-Jensen and Gutin~\cite{BG98} raised the following two conjectures, extending this result to longest paths and to two broader classes of digraphs.

\begin{conjecture}\label{conj:longest}
\cite[Conjecture~9.4]{BG98} (see also the algorithmic part of~\cite[Problem~4]{BJ} and~\cite[Conjecture~7.3.7]{BG}). There is a polynomial algorithm that, given a semicomplete digraph $D$ and distinct vertices $x,y\in V(D)$, finds a longest $(x,y)$-path or reports that none exists.
\end{conjecture}
\begin{conjecture}\label{conj:local}
\cite[Conjecture~9.5]{BG98} (see also~\cite[Conjecture~7.3.8]{BG}). There is a polynomial algorithm which, given an extended semicomplete digraph or a locally semicomplete digraph $D$ and distinct vertices $x,y\in V(D)$, decides whether $D$ has a Hamilton $(x,y)$-path and finds such a path if one exists.
\end{conjecture}
Guo~\cite{GuoHC} proved that every $4$-strong locally semicomplete digraph is Hamiltonian-connected. For further results on locally semicomplete digraphs, path connectivity and weighted paths without prescribed ends, see~\cite{BJ90,BGV,GutinLP,BGWeight,XG,GT}. For the weighted problem, let $\omega(v)$ denote the weight of a vertex $v\in V(D)$ and let $\boldsymbol{\omega(U)}=\sum_{v\in U}\omega(v)$ for $U\subseteq V(D)$. The weight of a subdigraph $H$ is $\omega(V(H))$.
\begin{theorem}\label{mixed}
Let $k\ge0$ be an integer and let $D$ be a digraph of order $n$ with nonnegative integer vertex weights. Suppose that each strong component of $D$, with vertex set $B$,
satisfies at least one of the following conditions.
\setcounter{condition}{0}
\begin{itemize}[wide=17pt,nosep]
\conditem{type:local} $D[B]$ is locally semicomplete.
\conditem{type:core} A set $Z_B\subseteq B$ of size at most $k$ is given
such that every strong component of $D[B]-Z_B$ is semicomplete.
\conditem{type:cert} $D[B]$ is a $2$-strong extended semicomplete digraph
in which at most one part has order one, and \eqref{expansion} holds with $D[B]$ in place of $D$.
\end{itemize}
For distinct $x,y\in V(D)$ one can find a maximum-weight $(x,y)$-path
or determine that no $(x,y)$-path exists in time $n^{O(k+1)}$ times a
polynomial in the bit length of the weights.
\end{theorem}

Taking all weights equal to one in Theorem~\ref{mixed} confirms Conjecture~\ref{conj:longest} and the locally semicomplete case of Conjecture~\ref{conj:local}.

Our proofs use circulations in the quotient of extended digraphs, spanning linkages in highly connected tournaments and path merging in semicomplete digraphs.

The rest of the paper is organized as follows. Section~\ref{sec:framework} presents notation and known results. Sections~\ref{sec:counter} and~\ref{sec:quotient} contain the proofs of Theorems~\ref{negative} and~\ref{positive}, respectively. In Section~\ref{sec:rootopt} we prove a result on maximum-weight cycles through a prescribed vertex, which is applied in Section~\ref{sec:assembly} to prove Theorem~\ref{mixed}.

\section{Terminology and preliminaries}\label{sec:framework}\label{sec:tools}

Notation and terminology not defined here follow Bang-Jensen and Gutin~\cite{BG}. All digraphs are finite and have no loops or parallel arcs, but may contain oppositely directed arcs. A directed multigraph may contain parallel arcs, which are regarded as distinct arcs. For a digraph $D$, write $n=|V(D)|$ when there is no ambiguity. All paths and cycles are directed; the length of a path or cycle is the number of arcs. A path may have order one. A \textbf{cycle factor} is a spanning subdigraph consisting of vertex-disjoint cycles. The notation $\boldsymbol{[d]}$ denotes $\{1,\ldots,d\}$ for a positive integer $d$. For disjoint vertex sets $X,Y$ of $D$, $\boldsymbol{X\to Y}$ means that $xy\in A(D)$ for every $x\in X$ and $y\in Y$; a vertex may replace a one-element set in this notation. We write $\boldsymbol{\kappa(D)}$ and $\boldsymbol{\alpha(D)}$ for the connectivity and independence number of $D$, respectively. A digraph is \textbf{$k$-strong} if $|V(D)|\ge k+1$ and $D-S$ is strong for every $S\subseteq V(D)$ with $|S|<k$. For convenience, strong components are identified with their vertex sets.

The following theorem is used to find factors with prescribed ends.
\begin{theorem}\label{thm:hall}
\cite{Hall}. Let $H$ be a bipartite graph with parts $X,Y$ of equal order. Then $H$ has a perfect matching if and only if $|N_H(S)|\ge |S|$ for every $S\subseteq X$.
\end{theorem}
The maximum-weight perfect matching problem in bipartite graphs with integer edge weights is an assignment problem~\cite{Kuhn} and can be solved in polynomial time~\cite[Theorem~4.10.8]{BG}.

The following form of the Euler tour theorem is used to lift circulations to cycles.
\begin{theorem}\label{thm:euler}
\cite[Theorem~1.7.2]{BG}. Let $H$ be a directed multigraph with $d_H^+(v)=d_H^-(v)$ for every $v\in V(H)$. Each connected component of the underlying graph of $H$ containing an arc has a closed trail containing every arc of that component.
\end{theorem}

The max-flow min-cut theorem gives a polynomial algorithm for deciding whether a digraph is $h$-strong and finding a separating set of fewer than $h$ vertices when one exists.
For a digraph $H$ of order greater than $h$, consider each ordered pair $u\ne v$ with $uv\notin A(H)$. Split each
other vertex into two vertices joined by an arc of capacity one,
directing incoming arcs to the first and outgoing arcs from the second.
Give the original arcs capacity $|V(H)|+1$. Removing all splitting
arcs separates $u$ from $v$, so any minimum cut uses only splitting
arcs. Conversely, if $|S|<h$ and $H-S$ is not strong, some ordered
pair $u,v$ in $H-S$ has no $(u,v)$-path, so $uv\notin A(H)$.
The max-flow min-cut theorem~\cite[Theorem~4.5.3]{BG} therefore gives a smallest such set $S$ in polynomial time. If no pair has a cut of capacity
less than $h$, then $H$ is $h$-strong.

We use the following theorem of Ghouila-Houri to join paths into a cycle.

\begin{theorem}\label{ghouri}
\cite[Corollary~6.4.2]{BG}. Let $H$ be a strong digraph of order $q\ge3$. If $d_H^+(v)+d_H^-(v)\ge q$ for every $v\in V(H)$, then $H$ has a Hamilton cycle.
\end{theorem}

The following result due to Gutin is used in the proof of Theorem~\ref{positive}.
\begin{theorem}\label{gutin}
\cite{GutinHC} (see also~\cite[Theorem~6.6.5]{BG}). An extended semicomplete digraph has a Hamilton cycle if and only if it is strong and has a cycle factor. A Hamilton cycle can be found in polynomial time when one exists.
\end{theorem}

The following result due to Guo allows the algorithm to treat $4$-strong locally semicomplete digraphs.
\begin{theorem}\label{guolocal}
\cite{GuoHC} (see also~\cite[Corollary~7.3.11]{BG}). Every $4$-strong locally semicomplete digraph is Hamiltonian-connected.
\end{theorem}

To join several disjoint paths in a prescribed order, we use the following two results due to Guo and Pokrovskiy.
\begin{theorem}\label{orientation}
\cite{GuoOrient} (see also~\cite[Theorem~11.10.4]{BG}). For every integer $a\ge2$, every $(3a-2)$-strong semicomplete digraph contains an $a$-strong spanning tournament.
\end{theorem}

\begin{theorem}\label{pok}
\cite[Theorem~1.5]{P}. There exists an integer $c\ge2$ such that for every positive integer $r$, every $cr$-strong tournament $T$ and any $2r$ distinct vertices $u_1,v_1,\ldots,u_r,v_r\in V(T)$, there are vertex-disjoint $(u_i,v_i)$-paths $P_i$ in $T$ for $i\in[r]$ with $\bigcup_{i\in[r]}V(P_i)=V(T)$.
\end{theorem}

Theorem~\ref{pok} also follows from Kang and Kim~\cite[Theorem~1.6 of arXiv v2]{KK} with $c=10^{14}$. For $r=1$, apply Theorem~\ref{guolocal}. For $r\ge2$, let $N=|V(T)|$ and choose $r$ integers $\ell_i\in\{\lfloor N/r\rfloor,\lceil N/r\rceil\}$ summing to $N$. Since $N\ge 2r$, each $\ell_i$ is at least $N/(100r)$. Kang and Kim's theorem gives vertex-disjoint $(u_i,v_i)$-paths of orders $\ell_i$. Their orders sum to $N$, so they span $T$.

To find an $(x,y)$-factor, form a bipartite graph with parts
$\{u^+:u\in V(D)\}$ and $\{u^-:u\in V(D)\}$ and edges $u^+v^-$
for $uv\in A(D)$. Delete $y^+$ and $x^-$. The arcs corresponding
to a perfect matching give each vertex except $y$ one successor and
each vertex except $x$ one predecessor. Following successors from $x$
therefore gives an $(x,y)$-path, and the remaining vertices lie on
disjoint cycles. Conversely, each $(x,y)$-factor gives a perfect matching.

\begin{lemma}\label{hall}
Let $D$ be a digraph of order at least three. Then $D$ has a $(u,v)$-factor
for every ordered pair of distinct vertices $u,v$ if and only if
\eqref{expansion} holds. In particular, $\kappa(D)>\alpha(D)$ implies
\eqref{expansion}.

One perfect matching test and one strong connectivity test suffice to decide~\eqref{expansion}. If it holds, an $(x,y)$-factor can be obtained in polynomial time from the matching for every choice of distinct $x,y\in V(D)$.
\end{lemma}
\begin{proof}
If~\eqref{expansion} holds, the condition in Theorem~\ref{thm:hall} holds for every proper subset
of the first part of the full bipartite graph. Any $n-1$ vertices there
have all $n$ possible neighbours, so the entire part also satisfies
the condition in Theorem~\ref{thm:hall}. Hence, if there is no perfect matching,~\eqref{expansion} fails.

Write a perfect matching as $\{u^+\pi(u)^-:u\in V(D)\}$, where
$\pi$ is a permutation of $V(D)$.
Define a digraph $J$ by $V(J)=V(D)$ and $A(J)=\{uv:u,v\in V(D),\ u\ne v,\ u\pi(v)\in A(D)\}$. For $u\in V(D)$, the matching gives $u\pi(u)\in A(D)$. The other
out-neighbours of $u$ in $D$ are precisely the vertices $\pi(v)$ with
$uv\in A(J)$. Thus for every $X\subseteq V(D)$,
\[
 N_D^+(X)=\pi\bigl(X\cup N_J^+(X)\bigr).
\]
Thus \eqref{expansion} holds if and only if every nonempty proper set
of vertices of $J$ sends an arc to its complement, that is, $J$ is strong.

In particular, if~\eqref{expansion} holds, $J$ is strong. Take a path $v_0\cdots v_q$ from $\pi^{-1}(x)$ to
$y$ in $J$. Remove the matching edges at $v_0^+,\ldots,v_q^+$ and
match $v_i^+$ to $\pi(v_{i+1})^-$ for $i<q$. The arcs of the path
in $J$ guarantee the existence of these edges. The new matching covers every vertex except $v_q^+=y^+$ and $\pi(v_0)^-=x^-$. Hence it gives an $(x,y)$-factor of $D$. If $q=0$, deleting the edge $y^+x^-$ from the perfect matching gives the desired factor.

Suppose that $D$ has an $(x,y)$-factor for every choice of distinct $x,y\in V(D)$. Let $\varnothing\ne X\subsetneq V(D)$ and choose $y\notin X$. For any $x\ne y$, the vertices of $X$ have distinct successors in an $(x,y)$-factor, whence $|N_D^+(X)|\ge|X|$. If $|X|\ge2$, choose $x\in N_D^+(X)\setminus\{y\}$. Since no arc enters $x$ in an $(x,y)$-factor, the $|X|$ successors lie in $N_D^+(X)\setminus\{x\}$. Thus $|N_D^+(X)|\ge|X|+1$. If $X=\{u\}$ and $u$ has only one out-neighbour $v$, choose $y\notin\{u,v\}$. In a $(v,y)$-factor, $v$ has in-degree zero, so $u$ has no successor even though $u\ne y$, a contradiction. Hence~\eqref{expansion} also holds when $|X|=1$.

Finally, suppose that $\kappa(D)>\alpha(D)$. For every $\varnothing\ne X\subsetneq V(D)$, set $I=X\setminus N_D^+(X)$ and $S=N_D^+(X)\setminus X$. Since
\[
 |N_D^+(X)|=|X|-|I|+|S|,
\]
the desired inequality follows if $|S|>|I|$. If $I=\varnothing$, then $S\ne\varnothing$ since $D$ is strong. Suppose therefore that $I\ne\varnothing$. By the definition of $I$, no vertex of $I$ receives an arc from $X$, so $I$ is independent. If $|S|<\kappa(D)$, then $D-S$ is strong and has order at least two. Since no arc leaves $X$ in $D-S$, it follows that $V(D-S)=X$. Every vertex of $I$ has in-degree zero in $D[X]$, contrary to the strong connectivity of $D-S$. Hence $|S|\ge\kappa(D)>\alpha(D)\ge|I|$, as desired.
\end{proof}

\section{Proof of Theorem~\ref{negative}}\label{sec:counter}

\subsection{Proof sketch}

The desired example is an extended tournament $D_t$ with three parts $A,B,C$ of order $t$ and three further vertices $x,z,y$. The construction satisfies $\kappa(D_t)>\alpha(D_t)$, so Lemma~\ref{hall} guarantees all the required factors. The construction has $N^+(A)=B\cup\{x\}$ and $N^-(C)=B\cup\{y\}$. Since $x$ has no predecessor and $y$ has no successor in an $(x,y)$-factor, the vertices of $B$ must have predecessors in $A$ and successors in $C$. It follows that the successor of $x$ and the predecessor of $y$ in any $(x,y)$-factor must both be $z$. Thus no $(x,y)$-factor consists of a Hamilton path.

\subsection{Auxiliary lemmas}\label{sec:closing}

For distinct vertices $x,y$ of $D$, let $\boldsymbol{D^{xy}}$ be obtained by adding
a vertex $w$ of weight zero and precisely the arcs $yw,wx$. Every
cycle through $w$ in $D^{xy}$ uses both arcs. Thus deleting $w$ gives
a weight-preserving bijection from these cycles to the $(x,y)$-paths
in $D$. Closing the path of an $(x,y)$-factor through $w$ gives a
bijection to the cycle factors of $D^{xy}$.

Let $D=Q[I_1,\ldots,I_d]$, $x\in I_s$ and $y\in I_t$, where $s,t\in[d]$ need not be distinct. Project each vertex of $I_i$ to $i$ in $D^{xy}$ and leave $w$ fixed. The arcs incident with $w$ project to $tw$ and $ws$. A \textbf{circulation} on the resulting digraph assigns a nonnegative integer multiplicity to every arc, such that the total multiplicities of arcs entering and leaving each vertex are equal. The \textbf{support} of a circulation $f$ consists of the arcs of positive multiplicity and their ends. Connectivity of the support refers to its underlying graph.

For $\{x,y\}\subseteq U\subseteq V(D)$ and $i\in[d]$, set $a_i=|U\cap I_i|$. The projection of a cycle factor of $(D[U])^{xy}$ gives a circulation $f$ satisfying
\begin{equation}\label{balance}
 d_f^+(w)=d_f^-(w)=1,\qquad d_f^+(i)=d_f^-(i)=a_i\quad\text{for every }i\in[d],
\end{equation}
where degrees are counted with multiplicity. For $X\subseteq V(Q)$, let $\boldsymbol{f[X]}$ and $\boldsymbol{r_f(X)}$ denote the total multiplicities of arcs with both ends in $X$ and arcs entering $X$, respectively. Summing the in-degrees over $X$ in~\eqref{balance} gives
\begin{equation}\label{cutcount}
 r_f(X)=\sum_{i\in X}a_i-f[X].
\end{equation}
Summing the out-degrees gives the same expression for the total multiplicity of arcs leaving $X$. The following lemma characterizes the circulations corresponding to factors and Hamilton paths.

\begin{lemma}\label{root}
$D[U]$ has an $(x,y)$-factor if and only if there is a
circulation satisfying \eqref{balance}. It has a Hamilton $(x,y)$-path
if and only if such a circulation can be chosen with
\begin{equation}\label{connected}
 r_f(X)\ge1\qquad\text{whenever }X\subseteq V(Q),\quad \sum_{i\in X}a_i>0.
\end{equation}
In the latter case $r_f(X)$ is the number of maximal consecutive
sequences of visits to $X$ on an Euler tour starting at $w$ and using $f(e)$ copies of each arc $e$.
\end{lemma}
\begin{proof}
Suppose that $D[U]$ has an $(x,y)$-factor. Adding $w$ and the arcs $yw,wx$ to the path of this factor gives a cycle factor of $(D[U])^{xy}$. Since each vertex of $U$ is on precisely one of the cycles, the sum of the projections of the cycles satisfies~\eqref{balance}.

Conversely, suppose that a circulation $f$ satisfies~\eqref{balance}. By Theorem~\ref{thm:euler}, each connected component of the underlying graph of the support of $f$ has an Euler tour (with $f(e)$ copies of an arc $e$). There are precisely $a_i$ visits to $i$ on the tours, by the in-degree equality in~\eqref{balance}. Assign the vertices of $U\cap I_i$ bijectively to these visits for each $i\in[d]$, assigning $x$ to the visit immediately after $w$ and $y$ to the visit immediately before $w$. This assignment is possible even when $s=t$, since the tour through $w$ has at least two visits to $s$: otherwise the tour would consist only of $ws,sw$, contrary to $a_s\ge2$. Since $I_i\to I_j$ whenever $ij\in A(Q)$, every arc copy between parts lifts to an arc of $D[U]$. The two arcs at $w$ lift to $yw$ and $wx$. Hence the lifted tours form a cycle factor of $(D[U])^{xy}$, and deleting $w$ gives the desired $(x,y)$-factor.

The next claim is that the support of $f$ is connected if and only if~\eqref{connected} holds. Indeed, if a component of the underlying graph of the support avoids $w$, then the vertex set $X$ of the component satisfies $\sum_{i\in X}a_i>0$ and $r_f(X)=0$. Conversely, if there is a set $X$ with $\sum_{i\in X}a_i>0$ and $r_f(X)=0$, then no arc of the support enters or leaves $X$, by~\eqref{cutcount}; as $w\notin X$, the support is disconnected. Thus~\eqref{connected} is equivalent to connectedness of the support. In this case the above construction uses one Euler tour and gives a Hamilton $(x,y)$-path. Conversely, adding $w$ to a Hamilton $(x,y)$-path and projecting the resulting cycle gives a circulation with connected support.

Since $w\notin X$, each maximal consecutive sequence of visits to $X$ on the Euler tour starting at $w$ begins with a distinct arc entering $X$. Each arc entering $X$ begins such a sequence. Thus the number of these sequences is $r_f(X)$.
\end{proof}

Write $\boldsymbol{\ell_D(x,y)}$ for the maximum weight of an $(x,y)$-path and
$\boldsymbol{\phi_D(x,y)}$ for the maximum of $\omega(U)$ over the sets $U$ for which
$D[U]$ has an $(x,y)$-factor. By convention, $\max\varnothing=-\infty$.
By Lemma~\ref{root}, with both maxima over sets $U$ containing $x,y$ and
circulations $f$ on the enlarged quotient,
\begin{equation}\label{objectives}
 \ell_D(x,y)=\max_{U,f}\{\omega(U):\eqref{balance},\eqref{connected}\},
 \qquad \phi_D(x,y)=\max_{U,f}\{\omega(U):\eqref{balance}\}.
\end{equation}
If $\phi_D(x,y)$ is finite, equality between the two maxima holds
precisely when some circulation attaining $\phi_D(x,y)$ has connected
support. If vertices of weight zero are allowed, equality of the two maxima does not guarantee a Hamilton $(x,y)$-path (see Proposition~\ref{loss}).

Let $D_t$ be the extended tournament with three independent parts $A,B,C$ of order $t\ge3$ and
three further vertices $x,z,y$. Take $A\to B\to C\to A$ and
$x\to z\to y\to x$. The remaining arcs are specified below. No opposite arcs are present.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{ccc}
\toprule
$v$ & Parts $U$ with $U\to v$ & Parts $U$ with $v\to U$\\
\midrule
$x$ & $A,C$ & $B$\\
$z$ & $C$ & $A,B$\\
$y$ & $B$ & $A,C$\\
\bottomrule
\end{tabular}
\end{center}
Granet's example~\cite[Section~4.1]{Granet} has parts $A\cup\{x\}$, $B\cup\{y\}$ and $C\cup\{z\}$ oriented cyclically in this order, with the triangle $xyzx$ reversed. It is not an extended tournament since $x$ and the vertices of $A$ are nonadjacent but have different out-neighbourhoods. To obtain $D_t$, add all arcs $A\to x$, $B\to y$ and $C\to z$, and reverse all arcs $A\to y$ and $B\to z$.

Let $D'_t$ be obtained from $D_t$ by deleting $z$ and reversing $yx$. This digraph is used at the end of the proof of Theorem~\ref{positive}. Since each independent set of an extended tournament is contained in one part, $\alpha(D_t)=\alpha(D'_t)=t$.

The two digraphs $D_t,D'_t$ have the following common properties.
\begin{lemma}\label{lem:counterfacts}
Let $D\in\{D_t,D'_t\}$. Then the following hold.
\begin{itemize}[wide=17pt,nosep]
\item[(a)] If $A\cup C\cup\{x,y\}\subseteq U\subseteq V(D)$ and $D[U]$ has an $(x,y)$-factor $F$, then $B\subseteq U$, and every vertex of $B$ has a predecessor in $A$ and a successor in $C$ in $F$.
\item[(b)] If $S\subseteq V(D)$ satisfies $A\setminus S\ne\varnothing$, $B\setminus S\ne\varnothing$ and $C\setminus S\ne\varnothing$, then $D-S$ is strong.
\end{itemize}
\end{lemma}
\begin{proof}
To prove (a), let $U$ and $F$ be as in (a). Since
\[
                N_D^+(A)=B\cup\{x\},\qquad N_D^-(C)=B\cup\{y\},
\]
and no arc of $F$ enters $x$, the $t$ vertices of $A$ have distinct
successors in $B$. Thus $B\subseteq U$. Likewise, $y$ has
no successor in $F$, so the $t$ distinct predecessors of the vertices
of $C$ exhaust $B$. Every vertex of $B$ therefore has its predecessor
in $A$ and its successor in $C$. In particular the successor of $x$
and the predecessor of $y$ both lie outside $B$.

To prove (b), suppose that $A\setminus S,B\setminus S,C\setminus S$ are nonempty. Since $A\to B\to C\to A$, the digraph $D[(A\cup B\cup C)\setminus S]$ is strong. By the table, every vertex of $V(D)\setminus(A\cup B\cup C\cup S)$ has an in-neighbour and an out-neighbour in this subdigraph. Hence $D-S$ is strong.
\end{proof}

\subsection{Proof of Theorem~\ref{negative}}
\begin{theoremproof}{negative}
The first claim is that $D_t$ is $(t+1)$-strong. Let $S\subseteq V(D_t)$ satisfy $|S|\le t$. By Lemma~\ref{lem:counterfacts}(b), $D_t-S$ is strong whenever all three parts $A,B,C$ meet $V(D_t)\setminus S$. Hence assume that $S\in\{A,B,C\}$.
Since $|A|=|B|=|C|=t$, all of $x,y,z$ belong to $V(D_t)\setminus S$. Every vertex of $(A\cup B\cup C)\setminus S$ has both an in-neighbour and an out-neighbour on the cycle $xzyx$, by the table. Thus $D_t-S$ is strong. Consequently, $\kappa(D_t)\ge t+1$. Deleting $B\cup\{z\}$ leaves $x$ with out-degree zero, since $N_{D_t}^+(x)=B\cup\{z\}$. Hence $\kappa(D_t)=t+1>\alpha(D_t)$, and Lemma~\ref{hall} gives a $(u,v)$-factor for every choice of distinct $u,v\in V(D_t)$.

By Lemma~\ref{lem:counterfacts}(a) with $U=V(D_t)$, neither the successor of $x$ nor the predecessor of $y$ in an $(x,y)$-factor belongs to $B$. Since $N_{D_t}^+(x)=N_{D_t}^-(y)=B\cup\{z\}$, both must be $z$. Hence the path in every $(x,y)$-factor is $xzy$. Let $A=\{a_1,\ldots,a_t\}$, $B=\{b_1,\ldots,b_t\}$ and $C=\{c_1,\ldots,c_t\}$. Since $A\to B\to C\to A$, the following is a Hamilton cycle of $D_t-\{x,z,y\}$.
\[
                 a_1 b_1 c_1\, a_2 b_2 c_2\,\cdots\, a_t b_t c_t\,a_1 .\qedhere
\]

\end{theoremproof}

In particular, $D_3$ is $4$-strong and has order $12$. For any $(x,y)$-factor of
$D_t$, close $xzy$ through $w$ and project the cycles. The resulting
circulation $f$ has multiplicity one on each arc of $wxzyw$ and $t$ on
each arc of $ABCA$. Hence
$r_f(\{A,B,C\})=0$ in Figure~\ref{fig:root}(a). Yet replacing
$c_ta_1$ by $c_t x z y a_1$ gives a Hamilton cycle of $D_t$, and
$y\,a_1b_1c_1\,z\,a_2b_2c_2\cdots a_tb_tc_t\,x$ is a Hamilton
$(y,x)$-path. We determine the weight lost when the path must run
from $x$ to $y$.

\begin{proposition}\label{loss}
For the vertices $x,y$ of $D_t$ in Theorem~\ref{negative} and any
nonnegative vertex weights,
\[
 \phi_{D_t}(x,y)=\omega(V(D_t)),\qquad
 \ell_{D_t}(x,y)=\omega(V(D_t))-\min_{v\in A\cup C}\omega(v).
\]
In particular a longest $(x,y)$-path has $3t+2$ vertices.
\end{proposition}
\begin{proof}
The first equality follows from Theorem~\ref{negative} and
nonnegativity. Suppose that an $(x,y)$-path $P$ contains $A\cup C$.
Then $P$ is an $(x,y)$-factor of $D_t[V(P)]$. By Lemma~\ref{lem:counterfacts}(a) with $U=V(P)$, the successor of $x$ and the predecessor of $y$ in $P$ both lie outside $B$. Hence $P=xzy$ since $N_{D_t}^+(x)=N_{D_t}^-(y)=B\cup\{z\}$, a contradiction. Thus every $(x,y)$-path omits a vertex of $A\cup C$, so $\ell_{D_t}(x,y)\le\omega(V(D_t))-\min_{a\in A\cup C}\omega(a)$. For the reverse inequality, note that the following $(x,y)$-paths omit only $c_t$ and only $a_t$, respectively.
\[
\begin{aligned}
 &x\,z\,(a_1b_1c_1)\cdots(a_{t-1}b_{t-1}c_{t-1})\,a_tb_t\,y,\\
 &x\,(b_1c_1a_1)\cdots(b_{t-1}c_{t-1}a_{t-1})\,b_tc_t\,z\,y .
\end{aligned}
\]
As permuting vertices within a part preserves all arcs, a vertex of minimum weight in $A\cup C$ can be omitted. This proves the second equality.
Taking unit weights gives the last assertion.
\end{proof}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[>=Stealth,font=\small,
 v/.style={circle,draw,inner sep=1pt,minimum size=5.4mm},
 zone/.style={v,fill=black!6},
 flowjoin/.style={->,thick,blue!60!black}]
\foreach \j/\offset/\mult in {0/0/t,1/7.48/{t-1}}{
 \begin{scope}[xshift=\offset cm]
 \node[v,fill=blue!8] (w\j) at (0,0) {$w$};
 \node[v] (x\j) at (1.36,0) {$x$};
 \node[v] (z\j) at (2.72,0) {$z$};
 \node[v] (y\j) at (1.36,-1.65) {$y$};
 \node[zone] (a\j) at (4.54,0) {$A$};
 \node[zone] (b\j) at (4.54,-1.65) {$B$};
 \node[zone] (c\j) at (6.06,-.825) {$C$};
 \draw[->] (w\j) -- (x\j);
 \draw[->] (x\j) -- (z\j);
 \draw[->] (y\j) -- (w\j);
 \draw[->] (a\j) -- node[left] {$t$} (b\j);
 \draw[->] (b\j) -- node[below right,inner sep=1pt] {$\mult$} (c\j);
 \draw[->] (c\j) -- node[above right,inner sep=1pt] {$\mult$} (a\j);
 \end{scope}
}
\draw[flowjoin] (z0) -- (y0);
\draw[flowjoin] (z1) -- (a1);
\draw[flowjoin] (b1) -- (y1);
\node at (3.03,-2.38) {(a) All vertices};
\node at (10.51,-2.38) {(b) One vertex of $C$ omitted};
\end{tikzpicture}
\caption{The support of the projected circulation for $D_t$. Each
unlabelled arc has multiplicity one. In (b) the first path in
the proof of Proposition~\ref{loss} omits $c_t$. The arcs $zA$ and $By$
replace $zy$, and $BC,CA$ each lose one copy. Thus $zA$ is the unique
arc entering $\{A,B,C\}$.}\label{fig:root}
\end{figure}

\section{Proof of Theorem~\ref{positive}}\label{sec:quotient}

\subsection{Proof sketch}

By Lemma~\ref{hall}, condition~\eqref{expansion} guarantees an $(x,y)$-factor for any distinct $x,y\in V(D)$. The projection of the path in the factor contains a path $R$ in the quotient. Reserving one vertex in each part visited by $R$ leaves a cycle factor and removes at most one part. Since $D$ is $2$-strong, the quotient on the other vertices is strong. Theorem~\ref{gutin} gives a Hamilton cycle on these vertices. Combining the projected cycle with $R$ gives a circulation with connected support and the required multiplicities, so Lemma~\ref{root} gives a Hamilton $(x,y)$-path.

\subsection{Auxiliary lemmas}\label{sec:algorithm}

To compute $\phi_D(x,y)$, delete $y^+,x^-$ and give each remaining
edge $u^+v^-$ weight $\omega(u)$. Add $u^+u^-$ of weight zero for
$u\notin\{x,y\}$. Omitting the vertices $u$ matched by $u^+u^-$
turns a perfect matching into a factor on the remaining set $U$.
Conversely, each such factor extends uniquely to a perfect matching.
The weight of this matching is $\omega(U)-\omega(y)$ since $y^+$ is absent. Thus
adding $\omega(y)$ to the maximum weight of a perfect matching gives
$\phi_D(x,y)$, with value $-\infty$ if none exists. For integer vertex weights, ties can be broken in
favour of larger $U$ by giving each edge corresponding to an arc $uv$ weight
$(n+1)\omega(u)+1$. The extra $|U|-1$ units cannot offset a difference
of one in $\omega(U)$.

The following lemma is used to join the path and cycles of the $(x,y)$-factor obtained by Lemma~\ref{hall}.

\begin{lemma}\label{join}
Let $D=Q[I_1,\ldots,I_d]$ be a $2$-strong extended semicomplete digraph
in which at most one part has order one. Given an $(x,y)$-factor of $D$
for distinct $x,y$, one can find a Hamilton $(x,y)$-path in polynomial time.
\end{lemma}
\begin{proof}
By Lemma~\ref{root}, the desired path exists if there is a circulation with connected support satisfying~\eqref{balance} for $U=V(D)$. Let $x\in I_s$
and $y\in I_t$. Close the path of the factor through $w$ and project
all the cycles to obtain a circulation $f$.

The projection of the original path is an $(s,t)$-walk. Delete closed
subwalks to obtain an $(s,t)$-path $R$, taking $R=s$ if $s=t$.
Since every arc of $wRw$ occurs in the projection, the circulation obtained by subtracting one copy of each arc of $wRw$ from $f$ is nonnegative. The remaining circulation on $Q$ has
in-degree and out-degree
\begin{equation}\label{residual}
               r_i=|I_i|-\mathbf 1_{\{i\in V(R)\}}
               \qquad (i\in V(Q)).
\end{equation}
For each $i\in V(R)$, choose a vertex $v_i\in I_i$, and set $J=D-\{v_i:i\in V(R)\}$. The $r_i$ visits to $i$
on Euler tours of the remaining support components can be assigned
bijectively to $I_i\cap V(J)$. This gives a cycle factor of $J$.
The vertices $x,y$ are assigned to their prescribed visits when Lemma~\ref{root} is applied at the end.

The next claim is that $J$ is strong and meets an end part of $R$. Since $x,y$ are distinct and at most one part has order one, $\max\{|I_s|,|I_t|\}\ge2$. Hence $J$ meets an end part of $R$. Moreover, $J$ has a cycle factor, and every part is independent. Hence $J$ meets at least two parts. The quotient of $J$ equals $Q$ unless a part of order one, say $\{v\}$, is deleted, in which case it equals the quotient of $D-v$. In either case the quotient of $J$ is strong, since $D$ is
$2$-strong and paths project to walks.
A path between different indices lifts to a path between any prescribed
vertices of the corresponding parts of $J$. For two distinct vertices
in the same part, lift a cycle through its index using those vertices
at the two ends. Hence $J$ is strong.

Since $J$ is a strong extended semicomplete digraph with a cycle factor, Theorem~\ref{gutin} gives a Hamilton cycle $C$ of $J$. The projection of $C$ meets $wRw$ at an end of $R$. Thus the circulation given by the sum of these closed walks has connected support. Moreover, by~\eqref{residual}, the in-degree and out-degree of each $i\in[d]$ in this circulation equal $r_i+\mathbf 1_{\{i\in V(R)\}}=|I_i|$. Hence~\eqref{balance} holds with $U=V(D)$. Applying Lemma~\ref{root} gives a Hamilton $(x,y)$-path. All the operations, including the application of Theorem~\ref{gutin}, take polynomial time.
\end{proof}

\subsection{Proof of Theorem~\ref{positive}}\label{sec:two}

\begin{theoremproof}{positive}
Suppose that $D$ is Hamiltonian-connected. For every two distinct vertices $x,y\in V(D)$, a Hamilton $(x,y)$-path is an $(x,y)$-factor. Hence Lemma~\ref{hall} gives~\eqref{expansion}. Since $D$ is Hamiltonian-connected, $D$ is strong. For every $v\in V(D)$ and every $u\in V(D)\setminus\{v\}$, deleting $v$ from a Hamilton $(u,v)$-path leaves a spanning path of $D-v$ starting at $u$. Thus every vertex of $D-v$ reaches every other vertex of $D-v$. Hence $D-v$ is strong for every $v\in V(D)$, proving that $D$ is $2$-strong.

Conversely, strong connectivity of $D$ and each $D-v$ can be tested in polynomial time, and Lemma~\ref{hall} tests~\eqref{expansion}. If both conditions hold, the same lemma gives an $(x,y)$-factor for any distinct $x,y$ from one perfect matching, and Lemma~\ref{join} gives a Hamilton $(x,y)$-path.

It remains to show that the two conditions need not suffice when two parts have order one. Consider $D'_t$ defined before Lemma~\ref{lem:counterfacts}.

By Lemma~\ref{lem:counterfacts}(a) with $D=D'_t$ and $U=V(D'_t)$, the successor of $x$ in any $(x,y)$-factor lies outside $B$. Since $N_{D'_t}^+(x)=B\cup\{y\}$, the path is $xy$. By Lemma~\ref{lem:counterfacts}(b), to prove that $D'_t$ is $(t+1)$-strong it remains to show that $D'_t-S$ is strong for $S\in\{A,B,C\}$. After deleting $A,B$ or $C$,
respectively, the remaining quotient has the spanning cycle
\[
 B\to y\to C\to x\to B,\qquad
 x\to y\to C\to A\to x,\qquad
 A\to x\to B\to y\to A .
\]
Every arc between consecutive parts in the indicated direction is
present, so the remaining digraph is strong. Deleting $B\cup\{y\}$
leaves $x$ with out-degree zero. Hence $\kappa(D'_t)=t+1>\alpha(D'_t)$.
Thus $D'_t$ satisfies \eqref{expansion} by Lemma~\ref{hall}, yet has
no Hamilton $(x,y)$-path.
\end{theoremproof}

\section{Maximum-weight cycles through a prescribed vertex}\label{sec:rootopt}

Let $B$ satisfy condition~\partref{type:core} of Theorem~\ref{mixed}.
For distinct $u,v\in B$ consider $(D[B])^{uv}$ as in
Subsection~\ref{sec:closing}. Deleting $W=Z_B\cup\{w\}$ leaves $D[B]-Z_B$.
Thus the following theorem, with parameter $k+1$, suffices for this case.

\begin{theorem}\label{general}
Let $k\ge1$ be an integer and let $D$ have nonnegative integer vertex
weights. Let $w\in W\subseteq V(D)$,
where $|W|\le k$, and suppose that each strong component of $D-W$ is
semicomplete. One can find a maximum-weight cycle through $w$ or determine
that none exists in time $n^{O(k)}$ times a polynomial in the bit length
of the weights.
\end{theorem}
\subsection{Proof sketch}

Complete highly connected vertex sets of $D-W$ and construct a sequence of vertex sets. At each set in the sequence, a path merging argument bounds the number of maximal subpaths of a suitable maximum-weight cycle through $w$ by $O(k)$. A dynamic programme retains a maximum-weight path family for each set of ordered end pairs. Finally, successive contractions of arcs leaving the prescribed vertex preserve the optimum weight when the connectivity bound is sufficiently large; expanding the contracted arcs yields the desired cycle in $D$.

\subsection{Auxiliary lemmas}

Let $D,w,W,k$ be as in Theorem~\ref{general} and set $n=|V(D)|$. Let $T=V(D)\setminus W$, and let $B_1,\ldots,B_\ell$ be the
strong components of $D[T]$ in topological order. For the constant $c$
in Theorem~\ref{pok}, let $p=k+2$ and $h_*=(3c+1)p$.

Write $\boldsymbol{\fst R},\boldsymbol{\lst R}$ for the initial and terminal vertices of a path $R$.
The following lemma is used to merge two paths with one end prescribed.

\begin{lemma}\label{merge}
Let $R,S$ be vertex-disjoint paths in a semicomplete digraph $D$. There is a path $P$ with $V(P)=V(R)\cup V(S)$ in which the vertices of $R$ and $S$ appear in their original orders. If $(\fst R)(\fst S)\in A(D)$, then $P$ can be chosen with initial vertex $\fst R$. If $(\lst R)(\lst S)\in A(D)$, then $P$ can be chosen with terminal vertex $\lst S$.
\end{lemma}
\begin{proof}
The assertion about the initial vertex follows by induction on $|V(R)|+|V(S)|$. Since $D$ is semicomplete, at least one of the two possible arcs between $\fst R$ and $\fst S$ is present. Relabel $R,S$ if necessary and suppose that $(\fst R)(\fst S)\in A(D)$. Set $u=\fst R$. If $R$ has order one, take $uS$.
Otherwise apply induction to $R-u$ and $S$. The resulting path starts
at the successor of $u$ on $R$ or at $\fst S$. Both are out-neighbours of $u$.
Placing $u$ first gives the desired path. To prescribe the terminal vertex,
reverse every arc of the digraph. The reverse of $S$ starts at
$\lst S$, which now sends an arc to $\lst R$. Apply the first assertion
to the reverses of $S,R$ in this order and reverse the resulting path.
\end{proof}

Fix a vertex order to resolve ties in the induction. Write $\boldsymbol{J(R,S)}$
for the resulting path ending at $\lst S$ when $\lst R\to\lst S$,
and $\boldsymbol{J^+(R,S)}$ for the path starting at $\fst R$ when
$\fst R\to\fst S$. Only one end is prescribed in each construction.

Unlike the preceding construction, the next observation joins paths into cycles while retaining all arcs of the given paths.

\begin{observation}\label{order}
For $1\le i\le r$, let $s_i,t_i$ be the initial and terminal vertices
of a path $H_i$ in a digraph $D$. Suppose that the $H_i$ are pairwise
vertex-disjoint. Let $\pi$ be a permutation of $\{1,\ldots,r\}$. For
each $i$ let
\[
 L_i=t_i z_{i,1}\cdots z_{i,\ell_i}s_{\pi(i)}\qquad(\ell_i\ge0)
\]
be a walk of positive length in $D$. Suppose that the vertices $z_{i,j}$,
over all $i,j$, are distinct and lie outside $\bigcup_i V(H_i)$. Then the union of the
$H_i$ and the $L_i$ consists of vertex-disjoint cycles, one for each cycle of $\pi$, including fixed points.
\end{observation}
\begin{proof}
For each cycle $(i_1,\ldots,i_a)$ of $\pi$, follow $H_{i_j}$ and
then $L_{i_j}$ for $j=1,\ldots,a$. By disjointness, no vertex repeats
before the return to $s_{i_1}$, and different cycles of $\pi$ use
disjoint sets of vertices. If $s_i=t_i$ and $\pi(i)=i$, then $L_i$ itself is
a cycle of length at least two since $D$ has no loops.
\end{proof}

The following lemma is applied in Lemma~\ref{completion} to join paths in a prescribed order and cover a highly connected set.

\begin{lemma}\label{linkage}
Let $r,p$ be integers with $1\le r\le p$ and let $U\subseteq V(D)$ induce a
$(3c+1)p$-strong semicomplete digraph, where $c$ is as in
Theorem~\ref{pok}. Let $H_1,\ldots,H_r$ be vertex-disjoint
paths in $D$ with $2r$ distinct ends in $U$ and at most $p$ internal
vertices in $U$ altogether. Then $D$ has a cycle with vertex set
$U\cup\bigcup_i V(H_i)$ traversing $H_1,\ldots,H_r$ in this order.
\end{lemma}
\begin{proof}
Let $s_i=\fst H_i$, $t_i=\lst H_i$ and $s_{r+1}=s_1$. Let $Z$ be the
set of internal vertices of the $H_i$ in $U$. To construct disjoint $(t_i,s_{i+1})$-paths for $i\in[r]$, consider $D[U\setminus Z]$. This digraph is semicomplete
and has connectivity at least $(3c+1)p-|Z|\ge3cp$. By
Theorem~\ref{orientation} with $a=cp\ge2$, it contains a $cp$-strong
spanning tournament. Since $cp\ge cr$ and the $2r$ ends are distinct
and outside $Z$, Theorem~\ref{pok} gives disjoint $(t_i,s_{i+1})$-paths
covering $U\setminus Z$. All $2r$ ends occur as ends of these paths,
so their internal vertices avoid every $H_j$. Observation~\ref{order}
with $\pi=(1,\ldots,r)$ now gives the required cycle.
\end{proof}

For Lemma~\ref{cut}, the following result gives a cyclic order in which the paths can be joined by single arcs.

\begin{lemma}\label{cyclic}
Let $H_1,\ldots,H_q$ be vertex-disjoint paths in a digraph $D$.
For each $i$ let $s_i=\fst H_i$ and $t_i=\lst H_i$.
Let $f\ge0$ be an integer and $q\ge2f+2$. Suppose that for each $i$,
at most $f$ indices $j\ne i$ satisfy $t_i s_j\notin A(D)$ and at most
$f$ indices $j\ne i$ satisfy $t_j s_i\notin A(D)$. Then the paths admit a cyclic order
in which the last vertex of each path sends an arc to the first vertex
of the next.
\end{lemma}
\begin{proof}
Form a digraph $L$ on $\{1,\ldots,q\}$ with arc $ij$ precisely when
$i\ne j$ and $t_i s_j\in A(D)$. Among the $q-1$ possible out-neighbours of
$i$ at most $f$ are missing, and the same holds for its in-neighbours. Thus
$d_L^+(i),d_L^-(i)\ge q-1-f\ge q/2$, even if $s_i=t_i$.
For distinct $i,j$ with $ij\notin A(L)$, both $N_L^+(i)$ and
$N_L^-(j)$ lie in $V(L)\setminus\{i,j\}$. Their sizes sum to at least
$q$. Hence some $a$ lies in both sets, giving the path $iaj$. Thus
$L$ is strong. For $q=2$ both arcs are present. For $q\ge3$ every vertex
has total degree at least $q$, so Theorem~\ref{ghouri} applies. In either case a Hamilton cycle of $L$
gives a successor permutation $\pi$ with one cycle. The joining arcs
$t_i s_{\pi(i)}$ have no internal vertices, so Observation~\ref{order}
gives one cycle traversing all $H_i$ in $D$.
\end{proof}

The \textbf{completion} of a vertex set $U$ in $D$ is obtained by adding all missing arcs between distinct vertices of $U$. The next lemma shows that a cycle through $w$ in the resulting digraph can be lifted to $D$ while preserving all arcs of the cycle incident with $W$.

\begin{lemma}\label{completion}
Let $U\subseteq B_j$ and suppose that $D[U]$ is $h_*$-strong. For every
cycle $C$ through $w$ after completing $U$, there is a cycle $C'$ in
$D$ containing $V(C)$ and every arc of $C$ incident with a vertex
of $W$. If $C$ uses an added arc, then $C'$ can be chosen with $V(C')=V(C)\cup U$.
In particular, completing $U$ preserves the existence and the maximum
weight of a cycle through $w$.
\end{lemma}
\begin{proof}
If $C$ uses no added arc, take $C'=C$. Otherwise $|V(C)\cap U|\ge2$.
The next aim is to construct vertex-disjoint paths $H_1,\ldots,H_r$ with $r\le p$, $2r$ distinct ends in $U$ and at most $p$ internal vertices in $U$ altogether, such that all vertices of $V(C)\setminus U$ and all arcs of $C$ incident with $W$ lie on these paths. Lemma~\ref{linkage} can then be applied to join the paths and cover $U$.

For each pair of consecutive vertices $a,b$ of $V(C)\cap U$ in cyclic
order on $C$, consider the segment of $C$ from $a$ to $b$. If it has
an internal vertex, write it as $aRb$ and draw an auxiliary arc $ab$
with label $R$. Since added arcs have both ends in $U$, $aRb$ is a
path in $D$ even if $ab\notin A(D)$. A segment of length one gives
no auxiliary arc. At least one such segment is an added arc of
$C$. Since each auxiliary arc joins consecutive vertices of $V(C)\cap U$ in cyclic order and at least one consecutive pair has no auxiliary arc, these arcs form a union of vertex-disjoint paths on $U$.

An auxiliary arc is called \textbf{marked} if the corresponding label contains a vertex of $W$. There is
at least one marked arc since $w\in V(C)$, and at most $k$ since the
labels are disjoint. As $U\cap W=\varnothing$, every arc of $C$
incident with $W$ lies on a segment $aRb$ whose auxiliary arc is marked.

Among all spanning unions $F$ of vertex-disjoint paths on $U$, allowing
paths of order one, minimise $|A(F)|$ subject to the following conditions.
\setcounter{condition}{0}
\begin{itemize}[wide=17pt,nosep]
\conditem{forest:fixed} Each marked arc retains both ends and its entire label.
\conditem{forest:cover} The labels of the arcs of $F$ are nonempty paths
partitioning $V(C)\setminus U$. For each arc $ab$ labelled $R$,
$aRb$ is a path in $D$.
\end{itemize}
The original auxiliary paths satisfy both conditions. The arcs of
$F$ not fixed by \partref{forest:fixed} are unmarked. For each unmarked arc $ab$,
the path $aRb$ avoids $W$ by \partref{forest:fixed} and
\partref{forest:cover}. Since $a,b\in B_j$, the path cannot leave
$B_j$ and return in $D[T]$. Thus all unmarked labels lie in the
semicomplete digraph $D[B_j\setminus U]$.

\begin{claim}\label{few}
At most two arcs of $F$ are unmarked.
\end{claim}
\begin{proof}[Proof of the claim]
Let $a_1b_1,a_2b_2$ be any two unmarked arcs with labels $R_1,R_2$.
Since $D[B_j\setminus U]$ is semicomplete and $R_1,R_2$ are vertex-disjoint paths in this digraph, Lemma~\ref{merge} gives a path $R$ on $V(R_1)\cup V(R_2)$ from $\fst R_\alpha$ to $\lst R_\beta$ for some $\alpha,\beta\in\{1,2\}$.
After deleting both arcs, $a_\alpha$ has out-degree zero and $b_\beta$
has in-degree zero. The remaining digraph must contain a
$(b_\beta,a_\alpha)$-path, possibly of order one. Otherwise adding $a_\alpha b_\beta$ with label
$R$ creates neither a cycle nor a loop. Since $a_\alpha\to\fst R_\alpha$
and $\lst R_\beta\to b_\beta$ are arcs of $D$, this contradicts the
minimality of $|A(F)|$.

Since $F$ is a union of paths, it contains no cycle. Hence $\alpha\ne\beta$, since otherwise the path from $b_\alpha$ to $a_\alpha$ together with $a_\alpha b_\alpha$ would form a cycle in $F$. Thus the
two arcs lie on the same path of $F$. If $a_1b_1$ precedes $a_2b_2$,
the remaining path must run from $b_1$ to $a_2$. Hence every such
$R$ starts at $\fst R_2$ and ends at $\lst R_1$.

Suppose that $F$ has at least three unmarked arcs. On their common path
choose $a_1b_1,a_2b_2,a_3b_3$ in this order, with labels $R_1,R_2,R_3$.
Merge $R_1,R_2$ into $R$ as above. Applying the preceding two-arc argument to $R_2,R_3$ shows that $\fst R_2\to\fst R_3$ is impossible, since $J^+(R_2,R_3)$
would start at $\fst R_2$. Hence $\fst R_3\to\fst R_2=\fst R$.
By Lemma~\ref{merge}, $J^+(R_3,R)$ starts at $\fst R_3$ and ends at
$\lst R_3$ or $\lst R_1$. Delete all three arcs and use this path
as the label of $a_3b_3$ or $a_3b_1$, respectively. In the first case
the new arc belonged to $F$. In the second the unique path in $F$ from
$b_1$ to $a_3$ used the deleted arc $a_2b_2$, even if $b_1=a_2$ or
$b_2=a_3$. Thus neither choice creates a cycle. Both preserve the
marked arcs and cover the three labels exactly once, contradicting
the minimality of $|A(F)|$.
\end{proof}

By Claim~\ref{few}, $1\le |A(F)|\le k+2=p$. Replace every auxiliary
arc $ab$ by its path $aRb$. By \partref{forest:cover}, the nontrivial
components yield vertex-disjoint paths $H_1,\ldots,H_r$ with $2r$
distinct ends in $U$. A component with $d$ arcs has $d-1$ internal
vertices in $U$. Thus $1\le r\le p$ and the paths use $|A(F)|-r\le p-r$
such vertices in all. Since $D[U]$ is $(3c+1)p$-strong and semicomplete,
Lemma~\ref{linkage} gives a cycle $C'$ traversing all $H_i$ with
$V(C')=U\cup\bigcup_i V(H_i)=U\cup V(C)$. By \partref{forest:fixed},
$C'$ retains every arc of $C$ incident with $W$. The weight assertion
follows from nonnegativity and the inclusion of $D$ in its completion.
\end{proof}

Fix an integer $h\ge1$. To control the missing arcs across a cut,
let $G$ be obtained by completing every $U\subseteq T$ for which
$D[U]$ is $h$-strong. The following trees give $G$ and the cuts in
polynomial time.

For each $B_j$ form a rooted tree with root $B_j$. A node $U$ is a leaf if $|U|\le h$ or $D[U]$ is $h$-strong.
Otherwise find $S\subset U$ with $|S|<h$ such that $D[U]-S$ is not
strong, as in Section~\ref{sec:tools}. Let $A$ be the last strong component
in a topological order of $D[U]-S$ and let
$B=U\setminus(A\cup S)$. Both $A$ and $B$ are nonempty. No arc
goes from $A$ to $B$, so $B\to A$ by semicompleteness. The children of $U$ are $A\cup S$
and $S\cup B$, in this order.

The number of internal nodes is at most $|T|$. To see this, define $g(U)=\max\{0,|U|-h\}$ for every node $U$. At an internal node $U$, if both children have order greater than $h$, then
\[
g(U)-g(A\cup S)-g(S\cup B)=h-|S|\ge1.
\]
Otherwise at least one of the two terms $g(A\cup S)$ and $g(S\cup B)$ is zero and the other is at most $g(U)-1$, because both children are proper subsets of $U$. Thus $g(U)-g(A\cup S)-g(S\cup B)\ge1$ for every internal node. Summing over the rooted trees gives at most $\sum_{j\in[\ell]}g(B_j)\le |T|$ internal nodes.

To obtain $G$ it suffices to complete the leaves of order greater
than $h$. Each induces an $h$-strong digraph. Conversely, if
$L\subseteq T$ and $D[L]$ is $h$-strong, then $L$ lies in some $B_j$.
At any internal node containing $L$, the set $L$ cannot meet both
$A$ and $B$. Otherwise deleting $S\cap L$, of size less than $h$,
leaves no path from $L\cap A$ to $L\cap B$. Thus one child contains
$L$, and hence so does a leaf of order at least $|L|>h$.

Since all new arcs have both ends in some $B_j$, no arc is added between different strong components of $D[T]$. Hence $B_1,\ldots,B_\ell$ are also the strong components of $G[T]$. Suppose that $h\ge h_*$. Each leaf of order
greater than $h$ induces an $h_*$-strong digraph even after earlier
completions. For any cycle $C$ through $w$ in $G$, Lemma~\ref{completion}
applied in reverse order gives a cycle in $D$ containing $V(C)$ and
all arcs of $C$ incident with $W$.

For a node $U$ form a sequence from $\varnothing$ to $U$. At a leaf
add one vertex at a time. Otherwise follow the sequence for $A\cup S$,
delete the vertices of $S$ one at a time, then adjoin $A$ to every
set of the sequence for $S\cup B$. Concatenate the root sequences in
topological order, adjoining all earlier components to each set.
At every join, including those within the recursion, identify the equal end sets so that consecutive sets differ by exactly one vertex. For $T=\varnothing$ take just $\varnothing$.
There are $\sum |S|$ deletions over the internal nodes, hence
$|T|+2\sum |S|=O(hn)$ changes in all.

\begin{lemma}\label{scan}
Let $P$ occur in the sequence defined above and let $\overline P=T\setminus P$.
At a boundary between components no arc of $G$ goes from $\overline P$
to $P$. Within the sequence for $B_j$ every such arc lies in $G[B_j]$,
and for $X\subseteq P\cap B_j$ and $Y\subseteq\overline P\cap B_j$,
\begin{equation}\label{missing}
 \mu(X,Y):=|\{(x,y)\in X\times Y:yx\notin A(G)\}|
 \le h(|X|+|Y|).
\end{equation}
\end{lemma}
\begin{proof}
At a boundary between components all vertices of $P$ lie in earlier components than those of $\overline P$. The same ordering shows that, when $P$ splits $B_j$, an arc from $\overline P$ to $P$ has both ends in $B_j$. The next claim is~\eqref{missing}. The proof is by induction on the rooted tree for $B_j$, for sets $X,Y$ on opposite sides of the cut at a node $U$. If $U$ is a leaf, then either $|U|\le h$, giving $\mu(X,Y)\le |X||Y|\le h|X|$, or $U$ is completed, giving $\mu(X,Y)=0$.

At an internal node, $B\to A$. During the deletion of $S$ every
missing pair therefore meets $S$, giving $\mu(X,Y)\le |S|(|X|+|Y|)$.
During the sequence for either child, let $X',Y'$ be the intersections
of $X,Y$ with that child. Consider a missing pair $(x,y)\in X\times Y$
outside $X'\times Y'$. For the first child, $X'=X$ and $y\in B$,
so $x\in S$. For the second, $Y'=Y$ and $x\in A$, so $y\in S$.
Since the number of missing pairs outside $X'\times Y'$ is at most $|S|(|X\setminus X'|+|Y\setminus Y'|)$, the induction hypothesis and $|S|<h$ give
\[
 \mu(X,Y)\le h(|X'|+|Y'|)+|S|(|X\setminus X'|+|Y\setminus Y'|)
 \le h(|X|+|Y|).
 \qedhere
\]
\end{proof}

Fix $h\ge1$ and let $G$ be as in the construction preceding Lemma~\ref{scan}. For a cycle
$C$ through $w$ in $G$ and $P\subseteq V(G)\setminus\{w\}$, let
$\boldsymbol{\res_P(C)}$ be the family of maximal subpaths of $C$ in $P$.
Each such path starts at the head of a distinct arc of $C$ entering
$P$. Hence, by the count in \eqref{cutcount},
\[
 |\res_P(C)|=|V(C)\cap P|-|A(C)\cap(P\times P)|.
\]
Set $b=16h+2k+2$. The next lemma is used to bound $|\res_P(C)|$ separately for each vertex set $P$ in the sequence; the cycle may depend on $P$.

The construction merges two paths in $P$ and applies Lemma~\ref{cyclic} to join the resulting paths into one cycle.

\begin{lemma}\label{cut}
Let $P$ occur in the sequence of the construction preceding Lemma~\ref{scan} and let $C$ be
a cycle through $w$ in $G$. Suppose that $\mathcal F=\res_P(C)$ has
more than $b$ paths. Then some component $B_j$ meets both $P$ and $T\setminus P$.
There are distinct $R,S\in\mathcal F$ in $G[B_j]$ with
$\lst R\to\lst S$ and a cycle $C'$ through $w$ in $G$ such that
$V(C')=V(C)$ and
\begin{equation}\label{change}
          \res_P(C')=(\mathcal F\setminus\{R,S\})\cup\{J(R,S)\}.
\end{equation}
\end{lemma}
\begin{proof}
Let $E$ be the set of arcs of $C$ from $\overline P=T\setminus P$
to $P$ and let $m=|E|$. Each path in $\mathcal F$ begins with the head of an arc of $E$ or the successor of a vertex of $W$ on $C$. Since these successors are distinct and $|W|\le k$, it follows that $m\ge|\mathcal F|-k\ge b+1-k=16h+k+3$.
By Lemma~\ref{scan}, $P$ splits a component $B_j$ of $G[T]$ and
all arcs of $E$ lie in $G[B_j]$.

The first aim is to choose many arcs of $E$ whose initial and terminal vertices satisfy the hypotheses of Lemma~\ref{cyclic} after the merging operation. Set $f=\lfloor m/4\rfloor$.
Starting with $E'=E$, let $X,Y$ be the sets of heads and tails of
the arcs currently in $E'$, respectively. Remove an arc $yx$ from $E'$ if
$|X\setminus N_G^+(y)|>f$ or $|Y\setminus N_G^-(x)|>f$. Recompute
$X,Y$ after each removal and continue until neither inequality holds.
So far $C$ is unchanged.

The next claim is that $d:=|E\setminus E'|<8h$. Indeed, whenever an arc $yx$ is deleted from $E'$, at least $f+1$ missing arcs from the current set $Y$ to the current set $X$ have tail $y$ or head $x$. Since the arcs of $E$ have distinct heads and distinct tails, deleting $yx$ removes $x$ from $X$ and $y$ from $Y$. Hence none of these missing arcs is counted at a later deletion. The original sets of heads and tails of $E$ each have order $m$ and lie in $P\cap B_j$ and $\overline P\cap B_j$, respectively. By~\eqref{missing},
\[
 d(f+1)\le 2hm.
\]
Since $f+1>m/4$, it follows that $d<8h$.

Delete the $m-d$ arcs of $E'$ from $C$. Let $X,Y$ be the sets of heads and tails of the arcs of $E'$, respectively. The resulting $m-d$ paths start in $X$ and end in $Y$. Since the paths are vertex-disjoint and $|W|\le k$, at most $k$ paths meet $W$. Also, at most $d$ paths contain an arc of $E\setminus E'$. Hence, by $d\le8h-1$, at least
\[
 m-2d-k\ge(16h+k+3)-2(8h-1)-k=5
\]
paths avoid both $W$ and the arcs of $E\setminus E'$. Choose five of these paths. Each lies in $G[T]$ and has both ends in $B_j$. Since $B_j$ is a strong component of $G[T]$, every such path lies in $G[B_j]$. Moreover, each starts in $P$ and ends in $\overline P$. Since none contains an arc of $E$, no path returns to $P$ after leaving $P$.
Write the five paths as $U_iV_i$, $1\le i\le5$. Take $U_i$ to be the maximal initial segment in $P$, so $V_i$ lies in
$G[\overline P]$. Since an arc of $E'$ enters the first vertex of
$U_i$, we have $U_i\in\mathcal F$. Let $p_i=\lst U_i$ and $q_i=\fst V_i$.

In $G[\{p_1,\ldots,p_5\}]$ at most three vertices have out-degree at
most one. Indeed, if $a$ vertices have this property, they induce at
most $a$ arcs and, by semicompleteness, at least $\binom a2$. Among $q_1,\ldots,q_5$ at most one vertex has
in-degree zero in their induced subdigraph, since any two are adjacent.
Since $3+1<5$, some $q_i$ has an in-neighbour $q_\alpha$
in $\{q_1,\ldots,q_5\}$ while $p_i$ has at least two out-neighbours
in $\{p_1,\ldots,p_5\}$.
Choose one of these out-neighbours $p_\beta$ with $\beta\ne\alpha$.
Then $i,\alpha,\beta$ are distinct.

The arcs $p_ip_\beta$ and $q_\alpha q_i$ allow us to apply
Lemma~\ref{merge} in the semicomplete digraphs $G[P\cap B_j]$ and
$G[\overline P\cap B_j]$, respectively. Replace $U_\alpha V_\alpha,U_iV_i,U_\beta V_\beta$
by the two disjoint paths
\[
 U_\alpha J^+(V_\alpha,V_i)
 \qquad\text{and}\qquad
 J(U_i,U_\beta)V_\beta .
\]
The first path retains $p_\alpha q_\alpha$ because $J^+(V_\alpha,V_i)$
starts at $q_\alpha$. The second path retains $p_\beta q_\beta$ because
$J(U_i,U_\beta)$ ends at $p_\beta$. Together the two paths cover
exactly the vertices of the three original paths (Figure~\ref{fig:merge}).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[>=Stealth,font=\small,
piece/.style={draw,rounded corners=1.5pt,minimum height=6.5mm,minimum width=2.25cm,inner sep=1pt},
changed/.style={piece,draw=blue!55!black,fill=blue!6},
mergearc/.style={->,densely dashed,thick,blue!55!black,shorten >=2pt,shorten <=2pt}]
\foreach \x in {0,7.47}{
 \begin{scope}[xshift=\x cm]
 \draw[thin,dashed,black!55] (0,-1.58) -- (0,1.92);
 \node at (-2.03,2.09) {$P$};
 \node at (2.03,2.09) {$\overline P$};
 \end{scope}
}
\foreach \j/\y/\idx in {a/1.24/\alpha,i/0/i,b/-1.24/\beta}{
 \begin{scope}[yshift=\y cm]

 \node[piece] (u\j) at (-2.03,0) {$U_{\idx}$};
 \node[piece] (v\j) at (2.03,0) {$V_{\idx}$};
 \draw[->,thick] (u\j.east) -- (v\j.west);
 \node[above left,inner sep=1pt] at (u\j.north east) {$p_{\idx}$};
 \node[above right,inner sep=1pt] at (v\j.north west) {$q_{\idx}$};
 \end{scope}
}
\draw[mergearc] (ui.east) to[out=-44,in=44] (ub.east);
\draw[mergearc] (va.west) to[out=-136,in=136] (vi.west);
\begin{scope}[xshift=7.47cm]
\node[piece] (ua2) at (-2.03,1.24) {$U_\alpha$};
\node[changed] (va2) at (2.03,1.24) {$J^+(V_\alpha,V_i)$};
\node[changed] (ub2) at (-2.03,-1.24) {$J(U_i,U_\beta)$};
\node[piece] (vb2) at (2.03,-1.24) {$V_\beta$};
\foreach \j/\idx in {a/\alpha,b/\beta}{
 \draw[->,thick] (u\j2.east) -- (v\j2.west);
 \node[above left,inner sep=1pt] at (u\j2.north east) {$p_{\idx}$};
 \node[above right,inner sep=1pt] at (v\j2.north west) {$q_{\idx}$};
}
\end{scope}
\node at (0,-2.04) {(a) The three original paths};
\node at (7.47,-2.04) {(b) The two new paths};
\end{tikzpicture}
\caption{The dashed arcs $p_i p_\beta$ and $q_\alpha q_i$ allow the
two applications of Lemma~\ref{merge}. Neither is required to lie on
$C'$. The arcs $p_\alpha q_\alpha$ and $p_\beta q_\beta$ remain on
$C'$, whereas $p_iq_i$ is deleted.}\label{fig:merge}
\end{figure}

The first vertex of $J(U_i,U_\beta)$ is the first vertex of $U_i$ or
$U_\beta$, and the last vertex of $J^+(V_\alpha,V_i)$ is the last
vertex of $V_\alpha$ or $V_i$. All other paths are unchanged. Thus
the new disjoint paths have initial and terminal sets $X'\subseteq X$
and $Y'\subseteq Y$. For $y\in Y'$ and $x\in X'$ it follows that
\[
 |X'\setminus N_G^+(y)|\le f,\qquad |Y'\setminus N_G^-(x)|\le f.
\]
To apply Lemma~\ref{cyclic}, it remains to check the number $q$ of resulting paths. Since $d\le8h-1$, $m\ge16h+k+3$, $k\ge1$ and $f\le m/4$, we have
\[
 q=m-d-1\ge m-8h\ge \frac{m+k+3}{2}\ge 2f+2.
\]
The two bounds on missing arcs hold for the ends of different paths. Hence Lemma~\ref{cyclic}, applied to the $q$ resulting paths, gives a cycle $C'$ with $V(C')=V(C)$. Since $w\in V(C)$, the cycle $C'$ contains $w$.
All joining arcs go from $\overline P$ to $P$, so no further paths
in $P$ are merged. This proves \eqref{change} for $R=U_i$ and $S=U_\beta$.
\end{proof}

For a family $\mathcal F$ of vertex-disjoint paths
in $G[P]$, let $\boldsymbol{V(\mathcal F)}=\bigcup_{R\in\mathcal F}V(R)$, and define
\[
           \boldsymbol{\sig(\mathcal F)}=\{(\fst R,\lst R):R\in\mathcal F\},
       \qquad
           \omega(\mathcal F)=\sum_{v\in V(\mathcal F)}\omega(v).
\]
A path of order one at $v$ gives $(v,v)$. The ordered pairs, rather than just the sets of initial and terminal vertices, must be preserved.

Extend the sequence preceding Lemma~\ref{scan} by adding the vertices of $W\setminus\{w\}$ one at a time, and denote the resulting sequence by $P_0,\ldots,P_s$. Thus $P_0=\varnothing$
and $P_s=V(G)\setminus\{w\}$. For each $i$, let $\mathcal A_i$ be the collection of path families retained at $P_i$. Each family is stored as a collection of paths, rather than just the set of ordered end pairs, since those pairs alone do not determine the effect of deleting a vertex.

For each family in $\mathcal A_{i-1}$, the following operations give the \textbf{extensions} to $P_i$.
\setcounter{condition}{0}
\begin{itemize}[wide=17pt,nosep]
\item[$\bullet$] If $P_i=P_{i-1}\cup\{v\}$, leave $v$ unused, take $v$ as a
path of order one, extend either end of a path by $v$, or join two
distinct paths $R,S$ by $(\lst R)v$ and $v(\fst S)$. Only choices
using arcs of $G$ are allowed.
\item[$\bullet$] If $P_i=P_{i-1}\setminus\{v\}$, delete $v$ and its incident
path arcs if present. Keep the nonempty subpaths on either side of $v$
and all paths avoiding $v$.
\end{itemize}

Each extension increases the number of paths by at most one. If
$P_i\subseteq T$ and $|\mathcal F|=b+1$, let $\mathcal J_i(\mathcal F)$
consist of all families obtained by replacing distinct $R,S\in\mathcal F$
by $J(R,S)$, where $\lst R\to\lst S$ and both paths lie in the strong
component of $G[T]$ split by $P_i$. If no component is split, let
$\mathcal J_i(\mathcal F)=\varnothing$. When $\mathcal F=\res_{P_i}(C)$
for a cycle $C$ through $w$, Lemma~\ref{cut} guarantees that at least
one of the replacements extends to a cycle on $V(C)$.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\small\hrule\smallskip
\refstepcounter{algorithm}\label{alg:paths}\textbf{Algorithm \thealgorithm. A maximum-weight cycle through \(w\) in the completed digraph \(G\)}\par
\smallskip
\textit{Input.} $G,w,\omega,T,b$ and the sequence $P_0,\ldots,P_s$ defined above.\par
\begin{tabbing}
\hspace{1.4em}\=\hspace{1.4em}\=\hspace{1.4em}\=\hspace{1.4em}\=\kill
$\mathcal A_0\gets\{\varnothing\}$.\\
\textbf{for} $i=1,\ldots,s$ \textbf{do}\\
\> $\mathcal B\gets\varnothing$.\\
\> \textbf{for each} extension $\mathcal F$ to $P_i$ of a family in $\mathcal A_{i-1}$ \textbf{do}\\
\>\> \textbf{if} $P_i\subseteq T$ and $|\mathcal F|=b+1$ \textbf{then} $\mathcal B\gets\mathcal B\cup\mathcal J_i(\mathcal F)$\\
\>\> \textbf{else} $\mathcal B\gets\mathcal B\cup\{\mathcal F\}$.\\
\> $\mathcal A_i\gets\varnothing$.\\
\> \textbf{for each} $E\in\{\sig(\mathcal F):\mathcal F\in\mathcal B\}$ \textbf{do}\\
\>\> Choose a maximum-weight $\mathcal F\in\mathcal B$ with $\sig(\mathcal F)=E$ and add it to $\mathcal A_i$.\\
\textbf{if} no $\{R\}\in\mathcal A_s$ satisfies $\lst R\to w\to\fst R$ \textbf{then return} no cycle.\\
\textbf{return} $wRw$ for a maximum-weight such $R$.
\end{tabbing}
\hrule
\end{minipage}
\par\medskip

For every $i$ with $P_i\subseteq T$, each family in $\mathcal A_i$ has at most $b$ paths. This follows by induction from $\mathcal A_0=\{\varnothing\}$, since an extension introduces at most one additional path and every family of $b+1$ paths is replaced or discarded.

\subsection{Proof of Theorem~\ref{general}}\label{sec:recovery}

\begin{theoremproof}{general}
\textit{Claim.} If $G$ has a cycle through $w$, then for every $0\le i\le s$ there is a maximum-weight cycle $C$ through $w$ with $\res_{P_i}(C)\in\mathcal A_i$.

The assertion holds for $i=0$ since $\mathcal A_0=\{\varnothing\}$.
Let $i\ge1$, $P=P_{i-1}$ and $P'=P_i$. By induction choose a maximum-weight
cycle $C$ through $w$ such that $\res_P(C)\in\mathcal A_{i-1}$. The first claim is that $\res_{P'}(C)$ is one of the extensions of $\res_P(C)$.

If $P'=P\setminus\{v\}$, deleting $v$ and its incident path arcs leaves
exactly $\res_{P'}(C)$, with no change if $v\notin V(C)$. Suppose that
$P'=P\cup\{v\}$. If $v\notin V(C)$ the family is unchanged. Otherwise
let $a,d$ be the predecessor and successor of $v$ on $C$. If neither
lies in $P$, add $v$ as a path of order one. If only $a$ lies in $P$,
append $v$ to the path ending at $a$. If only $d$ lies in $P$, place
$v$ before $d$ on the path starting at $d$. If both
lie in $P$, then $a$ ends one path of $\res_P(C)$ and $d$ starts
another. Indeed, if the two paths coincided, adjoining $v$ would give
all of $C$ inside $P'$, contrary to $w\notin P'$. Thus the paths can
be joined through $v$.

The next aim is to find a maximum-weight cycle $C'$ through $w$ with $\res_{P'}(C')$ among the families in $\mathcal B$. If $P'$ meets $W$ or $|\res_{P'}(C)|\le b$, take $C'=C$. Otherwise
$P'\subseteq T$, so $P\subseteq T$ as well, since no vertex of $W$
is ever deleted. Since $\res_P(C)$ has at
most $b$ paths, the extension has exactly $b+1$. By Lemma~\ref{cut}
at $P'$, some cycle $C'$ on $V(C)$ satisfies
$\res_{P'}(C')\in\mathcal J_i(\res_{P'}(C))$. Thus $V(C')=V(C)$ and
$\res_{P'}(C')\in\mathcal B$, so $C'$ is maximum-weight through $w$.

Finally, let $\mathcal F=\res_{P'}(C')$ and let $\mathcal F'\in\mathcal A_i$ be the family chosen for $\sig(\mathcal F)$. Thus $\sig(\mathcal F')=\sig(\mathcal F)$ and $\omega(\mathcal F')\ge\omega(\mathcal F)$. If $\mathcal F=\varnothing$ take $C''=C'$. Otherwise list the paths $H_1,\ldots,H_r$ of $\mathcal F$ in cyclic order on $C'$. Replace each $H_j$ by the unique path in $\mathcal F'$ with the same ordered ends. Retain the positive-length segment of $C'$ from $\lst H_j$ to $\fst H_{j+1}$, where $H_{r+1}=H_1$. Each such segment has an internal vertex by maximality of $H_j$ in $P'$. The internal vertices are distinct, lie outside $P'$ and include $w$. By Observation~\ref{order}, the replacement paths and retained segments form a cycle $C''$ through $w$ with $\res_{P'}(C'')=\mathcal F'$. Since $V(C'')\setminus P'=V(C')\setminus P'$, the weight difference is $\omega(\mathcal F')-\omega(\mathcal F)\ge0$. By maximality of $C'$, the cycle $C''$ is maximum-weight, proving the claim.

Deleting $w$ from a cycle through $w$ leaves one path $R$ in
$G[P_s]=G-w$. Conversely, $wRw$ is a cycle if $\lst R\to w\to\fst R$,
even when $R$ has order one.
The claim therefore shows that Algorithm~\ref{alg:paths} finds
a maximum-weight cycle through $w$ in $G$ or correctly reports that none exists.

\smallskip\noindent\textbf{Running time of Algorithm~\ref{alg:paths}.}
Each of the last $|W|-1$ additions increases the number of paths
by at most one, so no retained family has more than $b+k-1$ paths. For $a$ paths there are at most $n^{2a}$ possible sets
of ordered end pairs. Thus at every step
\[
 |\mathcal A_i|\le\sum_{a=0}^{b+k-1} n^{2a}=n^{O(h+k)}.
\]
Each extension involves at most two paths, giving $O((b+k)^2)$
choices per family. For each choice we examine at most $(b+k)^2$
ordered pairs and form the fixed path $J(R,S)$ for each eligible pair.
Thus $|\mathcal B|=n^{O(h+k)}$. Each family uses at most $n$ vertices,
so even comparing all pairs of families takes $n^{O(h+k)}$ operations.
Constructing the trees takes polynomial time. Summing over all
$O(hn+k)$ steps still gives $n^{O(h+k)}$ operations.

\smallskip\noindent\textbf{Contracting an arc.}
Let $H,v,W_H$ denote the current digraph, prescribed vertex and
set corresponding to $W$. Initially $(H,v,W_H)=(D,w,W)$. For fixed $h$ let $\widehat H$
be the completion of $H$ in the construction preceding Lemma~\ref{scan}. Let $C$ be a maximum-weight
cycle through $v$ in $\widehat H$ given by Algorithm~\ref{alg:paths}.

Suppose that $C$ uses an added arc. Let $a$ and $u$ be the predecessor
and successor of $v$ on $C$. Both $av$ and $vu$ lie in $H$, since
$v\in W_H$. Thus $C$ has at least three vertices and $a\ne u$.
Contract $vu$ in $H$ before completion. Replace $v,u$ by a vertex
$z$ of weight $\omega(v)+\omega(u)$ and keep every arc avoiding $v,u$.
For each remaining vertex $x\ne z$ include $xz$ if and only if $xv\in A(H)$,
and $zx$ if and only if $ux\in A(H)$. Call this digraph $H'$ and put
$W_{H'}=(W_H\setminus\{v,u\})\cup\{z\}$.

Replacing $xzy$ by $xvuy$ gives a weight-preserving bijection between
cycles through $z$ in $H'$ and cycles of length at least three using
$vu$ in $H$. This includes $x=y$, since $z$ may lie on a cycle of length
two. Also $|W_{H'}|\le k$ and
$H'-W_{H'}=H-(W_H\cup\{u\})$, whether or not $u\in W_H$.
Each strong component of $H'-W_{H'}$ lies in a strong component of
$H-W_H$ and is therefore semicomplete.

For any $h$, $H'$ has a cycle through $z$. On the $(u,a)$-segment
of $C$ replace each added arc by a path in the strong component of
$H-W_H$ containing its ends. Deleting closed subwalks gives a
$(u,a)$-path in $H-v$. Together with $av,vu$ it forms a cycle of
length at least three in $H$, possibly of smaller weight than $C$.

\smallskip\noindent\textbf{Preservation of the maximum weight.}
Keeping $h$ fixed, form $\widehat{H'}$ using $W_{H'}$.
The next claim is that the maximum weight of a cycle through $z$ in $\widehat{H'}$ is at most $\omega(V(C))$, with equality if $h\ge h_*$.
Indeed, every set inducing an $h$-strong subdigraph of $H'-W_{H'}$
induces the same subdigraph of $H-W_H$. By the construction preceding Lemma~\ref{scan},
every arc added to $H'$ is therefore present in $\widehat H$.
No such arc meets $z$. Expanding $z$ to $vu$ on any cycle through
$z$ in $\widehat{H'}$ gives a cycle of the same weight through $v$
in $\widehat H$, proving the upper bound.

Suppose that $h\ge h_*$. By the construction preceding Lemma~\ref{scan}, $H$ has a cycle
containing $V(C)$ and $vu$. The weight of this cycle is at least $\omega(V(C))$ by nonnegativity. Contracting $vu$ on this cycle gives a cycle through
$z$ in $H'\subseteq\widehat{H'}$, proving equality.

\smallskip\noindent\textbf{The algorithm for $D$.}
Start with $h=k$ and begin each round with $(D,w,W)$. If $\widehat D$
has no cycle through $w$, neither does $D$. Otherwise choose a maximum-weight
cycle $C$ through $w$ in $\widehat D$. Since $D$ is a spanning subdigraph of $\widehat D$, the weight $\tau$ of $C$ is an upper bound on the optimum in $D$.

If $C$ lies in $H$, undo all
contractions in reverse order to obtain a cycle of weight $\tau$ through
$w$ in $D$. Otherwise contract $vu$ in $H$. Let $C'$ be the cycle through
$z$ returned by Algorithm~\ref{alg:paths} in $\widehat{H'}$.
If $\omega(V(C'))<\tau$, double $h$ and restart from $D$, recomputing
$\tau$. Otherwise the claim gives $\omega(V(C'))=\tau$. Repeat with
$(H',z,W_{H'},C')$ in place of $(H,v,W_H,C)$.

Since the prescribed vertex belongs to the exceptional set, no added arc is incident with it. Consequently, a cycle of length two through the prescribed vertex uses no added arc. Each contraction reduces the order of the current digraph by one. Thus each round uses at most $n$ applications
of Algorithm~\ref{alg:paths}. For $h\ge h_*$ equality holds at every step. Since
$h_*/k=(3c+1)(1+2/k)\le3(3c+1)$, only a constant number of doublings
is needed, with $h<2h_*=O(k)$. No knowledge of $c$ is required.
Contracted vertices represent disjoint sets of original vertices,
so all path and cycle weights are at most $\omega(V(D))$. Their bit
lengths exceed the largest input bit length by at most
$\lceil\log_2 n\rceil$. This proves the asserted time bound.
\end{theoremproof}

\section{Proof of Theorem~\ref{mixed}}\label{sec:assembly}

\subsection{Proof sketch}

A path visits the strong components of $D$ in topological order, and its vertices in each component occur consecutively on the path. Hence the problem reduces to finding maximum-weight paths with prescribed ends in the strong components. For a locally semicomplete component, either the component is $4$-strong or deleting at most three vertices leaves semicomplete strong components. Theorem~\ref{guolocal} applies in the first case and Theorem~\ref{general} in the second. The same cycle algorithm handles components with a given set of at most $k$ vertices whose deletion leaves semicomplete strong components. Theorem~\ref{positive} handles the remaining case.

\subsection{Auxiliary lemmas}\label{sec:combining}

Fix $x\in V(D)$. Order the strong components of $D$ topologically, so that every arc between components goes from an earlier to a later component. Since a path meets each
component in at most one segment, it suffices for Theorem~\ref{mixed}
to solve the problem within each component.

For $u,v$ in a strong component $B$, write $\ell_B(u,v)=\ell_{D[B]}(u,v)$
if $u\ne v$ and
$\ell_B(u,u)=\omega(u)$. In topological order define
\begin{align}
 g_B(u)&=\max\bigl(\{0:u=x\}\cup
 \{\lambda(a):a\notin B,\ au\in A(D)\}\bigr),\label{arrival}\\
 \lambda(v)&=\max_{u\in B}\bigl(g_B(u)+\ell_B(u,v)\bigr).\label{global}
\end{align}
Here $\{0:u=x\}$ equals $\{0\}$ if $u=x$ and is empty otherwise. Only $\ell_B(u,v)$ includes the weight of $u$.

\begin{corollary}\label{lo}
Let $D$ be locally semicomplete with nonnegative integer vertex weights.
For any distinct $x,y\in V(D)$ one can find a maximum-weight $(x,y)$-path
or determine that none exists in polynomial time.
\end{corollary}
\begin{proof}
\textit{Claim.} If a weakly connected locally semicomplete digraph $D$ is not $4$-strong, there exists a set $S$ of at most three vertices such that each strong component of $D-S$ is semicomplete; such a set can be found in polynomial time.

If $|V(D)|\le4$, delete all but one vertex. Otherwise use
Section~\ref{sec:tools} to find a smallest set $S$ such that $D-S$
is not strong. Thus $|S|\le3$.

Suppose that $D-S$ is not weakly connected. Then $S\ne\varnothing$.
For $v\in S$, $D-(S\setminus\{v\})$ is strong by the choice of $S$.
Thus $v$ has an out-neighbour in each weak component of $D-S$.
Two such neighbours in different components are nonadjacent,
contrary to local semicompleteness.

Since $D-S$ is weakly connected but not strong, each strong component
is incident with an arc between components. Consider such an arc $ab$
from $A$ to $B$. No arc goes from $B$ to $A$, for otherwise $A\cup B$
would induce a strong digraph. If $a'\in A$ and $a\to a'$, then $a',b$
are out-neighbours of $a$, so $a'\to b$. Following paths from $a$ in
$A$ gives $A\to b$. For $u\in A$ and $b'\in B$ with $b'\to b$, the
in-neighbours $u,b'$ of $b$ are adjacent, so $u\to b'$. Following
paths in $B$ backwards from $b$ gives $A\to B$. Thus $A\subseteq N^-(b)$
and $B\subseteq N^+(a)$, so both induce semicomplete digraphs.

Let $H$ be the weak component of $D$ containing $x$. If $y\notin V(H)$
there is no $(x,y)$-path. Otherwise, if $H$ is $4$-strong,
Theorem~\ref{guolocal} and nonnegativity give
$\ell_D(x,y)=\omega(V(H))$. If $H$ is not $4$-strong, take $S$ in $H$
as in the claim. Deleting $W=S\cup\{w\}$ from $H^{xy}$ leaves
$H-S$, whose strong components are semicomplete. Since $|W|\le4$,
Theorem~\ref{general} and the bijection in Subsection~\ref{sec:closing}
give $\ell_D(x,y)$ in polynomial time.

To recover a path when $\ell_D(x,y)$ is finite, observe that
\[
 \ell_D(x,y)=\omega(x)+\max_{xv\in A(D)}\ell_{D-x}(v,y),
\]
where $\ell_{D-x}(y,y)=\omega(y)$. Indeed, the $(x,y)$-paths starting with $xv$ correspond
by deletion of $x$ to the $(v,y)$-paths in $D-x$. Choose a maximising
$v$ and repeat in $D-x$ unless $v=y$.
Induced subdigraphs remain locally semicomplete, so at most $n^2$
value calculations suffice.
\end{proof}

\subsection{Proof of Theorem~\ref{mixed}}

\begin{theoremproof}{mixed}
\textit{Claim.} For every $v\in V(D)$, $\lambda(v)$ is the maximum weight of a path from $x$ to $v$, where the path from $x$ to itself has order one.

The proof is by induction over the topological order of the strong components. Fix a component $B$ and a vertex $v\in B$. Let $u$ be the first vertex of $B$ on an $(x,v)$-path (allowing the trivial path if $v=x$). Either $u=x$ or
the predecessor $a$ of $u$ belongs to an earlier component. By induction
the weight before $u$ is at most $g_B(u)$, and the segment from $u$ to
$v$ has weight at most $\ell_B(u,v)$. Conversely, choose $u$ attaining a finite maximum in \eqref{global}.
If $u=x$, a maximum-weight $(u,v)$-path in $D[B]$ suffices. Otherwise take
$au$ attaining \eqref{arrival}. Since $a$ is in an earlier component than $B$, every $(x,a)$-path avoids $B$. Appending $au$ and a maximum-weight $(u,v)$-path in $D[B]$ to a path attaining $\lambda(a)$ therefore gives an $(x,v)$-path of weight $\lambda(a)+\ell_B(u,v)$.
Thus the choices attaining the finite maxima in \eqref{arrival}
and \eqref{global} also give a maximum-weight path.

By the claim, the desired path can be obtained from maximum-weight paths with prescribed ends in the strong components of $D$. Consider a strong component $B$ and distinct vertices $u,v\in B$.

If condition~\partref{type:local} holds, Corollary~\ref{lo} gives a maximum-weight $(u,v)$-path in $D[B]$ in polynomial time. 

If condition~\partref{type:core} holds, let $H=(D[B])^{uv}$ and $W=Z_B\cup\{w\}$. Since $|W|\le k+1$ and $H-W=D[B]-Z_B$, every strong component of $H-W$ is semicomplete. Thus Theorem~\ref{general}, applied to $H$ with parameter $k+1$, gives a maximum-weight cycle through $w$ or decides that none exists. By the weight-preserving bijection in Subsection~\ref{sec:closing}, deleting $w$ gives a maximum-weight $(u,v)$-path when such a path exists. 

If condition~\partref{type:cert} holds, Theorem~\ref{positive} gives a Hamilton $(u,v)$-path in $D[B]$. Nonnegativity of the weights implies that the path has maximum weight $\omega(B)$.

All three conditions can be tested in polynomial time. Test condition~\partref{type:local} by checking the two neighbourhoods of each vertex of $D[B]$, and condition~\partref{type:core} by computing the strong components of $D[B]-Z_B$. For condition~\partref{type:cert}, check
that equality or nonadjacency is an equivalence relation and that,
for each ordered pair of distinct classes, all arcs in that direction
are present or all are absent. This gives a semicomplete quotient.
Test the remaining conditions by Theorem~\ref{positive}. Since
$|Z_B\cup\{w\}|\le k+1$, solving at most $n^2$ local problems and
using \eqref{arrival} and \eqref{global} gives the stated bound even for $k=0$.
\end{theoremproof}

\section{Concluding remarks}\label{sec:conclusion}

Suppose that $U\subseteq B$ and a $(u,v)$-factor of $D[U]$ attains $\phi_{D[B]}(u,v)$.
If the projected circulation has connected support, Lemma~\ref{root}
gives a maximum-weight $(u,v)$-path in $D[B]$. Lemma~\ref{join} also gives
such a path if $D[U]$ is $2$-strong and extended semicomplete with at
most one part of order one. Proposition~\ref{loss} shows that a maximum-weight
path may otherwise have to omit a vertex of $U$.

\end{document}